\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,pdftitle={The minimum volume of overlapping capsule trades in binary cubes},pdfauthor={Daniel Cahill}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\wt}{\operatorname{wt}}
\title{The minimum volume of overlapping capsule trades in binary cubes}
\author{Daniel Cahill}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{0}
\makeatletter
\def\@makefnmark{}
\long\def\@makefntext#1{\parindent 1em\noindent #1}
\makeatother
\footnotetext{Independent researcher. Research portfolio: \url{https://daniel-cahill.drakokorian.chatgpt.site/}. ORCID: \href{https://orcid.org/0009-0009-0829-9389}{0009-0009-0829-9389}.}
\endgroup
\begin{abstract}
Shi, Krotov and Song asked what happens to the minimum volume of capsule trades in binary Hamming cubes when the capsules within either collection may overlap, but the pointwise sums of their characteristic functions must agree. We prove that the minimum volume is exactly two in every dimension $n\geq 3$, while no trade exists in dimensions one and two. The construction exchanges the two horizontal edges of a coordinate square for its two vertical edges, taking the union of the radius-one balls about the endpoints of each edge. Every cube vertex has the same multiplicity on both sides. A one-coordinate extension of the square distinguishes the four capsule subsets. This answers their overlapping-trade question, separately from their question about minimum volume of disjoint trades in odd dimensions.
\end{abstract}
\section{The overlapping question}
Let $Q_n=\{0,1\}^n$ with Hamming distance $d$, and let $B(a)=\{w:d(a,w)\leq 1\}$. For $d(a,b)\in\{1,2\}$, Shi, Krotov and Song~\cite{shi} call the subset $K(a,b)=B(a)\cup B(b)$ a \emph{capsule}. In their Definition 3 a capsule trade is a pair of nonempty collections $\mathcal X,\mathcal Y$ of capsules such that $\mathcal X\cap\mathcal Y=\varnothing$, the members of each collection are pairwise disjoint as subsets of the cube, and
\begin{equation}\label{eq:mass}
\sum_{K\in\mathcal X}\mathbf 1_{K}(w)=
\sum_{K\in\mathcal Y}\mathbf 1_{K}(w)\qquad(w\in Q_n).
\end{equation}
Their second question in Section 9 asks how the minimum volume changes when the pairwise disjointness of members within each collection is removed, with equality of characteristic-function sums retained. We call such a pair an \emph{overlapping capsule trade}. The collections remain disjoint from one another as collections of subsets: no capsule belongs to both. In particular distinct center-pair labels do not give different capsules if their underlying subsets agree.

The ordinary disjoint problem is solved in~\cite[Theorem 1]{shi} for even $n\geq4$, with sharp volume $2^{n/2-1}$. The distinct question concerning odd $n$ without overlaps is not considered here. The wider context of nearly perfect covering codes and extended bitrades is developed in~\cite{etzion,bespalov}.

\begin{theorem}\label{thm:main}
For every integer $n\geq3$, the minimum volume of an overlapping capsule trade in $Q_n$ is two. There are no overlapping capsule trades in $Q_1$ or $Q_2$.
\end{theorem}

\section{Proof}
The capsule-size formula is already recorded in the source~\cite[Proposition 1]{shi}. We include a direct proof valid for every positive dimension.
\begin{lemma}\label{lem:card}
Every capsule in $Q_n$ has size $2n$. Hence \eqref{eq:mass} implies $|\mathcal X|=|\mathcal Y|$ for every positive $n$, even if the members within either collection intersect.
\end{lemma}
\begin{proof}
The radius-one ball consists of its center together with the $n$ words obtained by a single bit flip. If $d(a,b)=1$, its intersection with the ball about $b$ consists of $a,b$: flipping any different coordinate from $a$ increases the distance from $b$ to two. If $d(a,b)=2$, the common neighbors are exactly the two words obtained from $a$ by flipping one of the two differing coordinates. In both allowed cases the intersection has size two, and therefore $|K(a,b)|=2(n+1)-2=2n$. Summing \eqref{eq:mass} over $w$ gives $2n|\mathcal X|=2n|\mathcal Y|$.
\end{proof}
A trade of volume one would require two single capsules with identical characteristic functions; the capsules would be equal as subsets, contrary to $\mathcal X\cap\mathcal Y=\varnothing$. Volume zero is excluded by nonemptiness. For $n=1,2$, every capsule is the whole cube by Lemma~\ref{lem:card}, and there is no trade.

Now take $n\geq3$ and write vertices as $(x,y,z)$ with $x,y\in\{0,1\}$ and $z\in\{0,1\}^{n-2}$. The four centers in the coordinate square are $c_{xy}=(x,y,0)$, where the last coordinate denotes the zero tail. For $i\in\{0,1\}$ write
\[
H_i=K(c_{0i},c_{1i}),\qquad V_i=K(c_{i0},c_{i1}).
\]
All four pairs of centers have Hamming distance one. Set $\mathcal X=\{H_0,H_1\}$ and $\mathcal Y=\{V_0,V_1\}$. We claim that their characteristic-function sums agree pointwise. In fact,
\begin{equation}\label{eq:point}
\mathbf 1_{H_0}(x,y,z)+\mathbf 1_{H_1}(x,y,z)
=\mathbf 1_{V_0}(x,y,z)+\mathbf 1_{V_1}(x,y,z)
=\begin{cases}
2,&\wt(z)=0,\\
1,&\wt(z)=1,\\
0,&\wt(z)\geq2.
\end{cases}
\end{equation}
For weight zero, every vertex on the square is within distance one of an endpoint of each of the four edges. For weight one, any center at distance at most one must have exactly the vertex's first two bits. Thus precisely $H_y$ and $V_x$ contain it. For weight at least two, no center can be at distance at most one. This proves \eqref{eq:point}.

It remains to check the capsules are different subsets. Choose a tail $e$ of weight one; this is possible exactly because $n\geq3$. On the four vertices $(x,y,e)$, the traces of $H_0,H_1$ are the two disjoint horizontal pairs and the traces of $V_0,V_1$ are the two disjoint vertical pairs. Every row and column meet in just one vertex, so none of these four traces are equal. Consequently all four capsule sets are different and the two collections really are disjoint. Equation~\eqref{eq:point} verifies the trade condition. Its volume is two, attaining the lower bound. This proves Theorem~\ref{thm:main}.

Both collections have a genuine overlap, namely the original coordinate square. For even $n\geq4$, the relaxed volume agrees with the ordinary volume at $n=4$ and is strictly smaller for every even $n\geq6$. The ordinary minimum in dimension seven is six by the exhaustive classification in~\cite[Section 8.2]{shi}, also strictly larger than the relaxed minimum. In dimension three an ordinary trade cannot exist, since two capsules of size six cannot be disjoint in an eight-vertex cube, but the construction above gives a relaxed trade there. These comparisons do not assume an answer to the ordinary odd-dimensional question.

\newpage
\section{Formal statement and scope}
The formal model uses Boolean functions on $\operatorname{Fin}(n)$ as vertices. A capsule is a finite \emph{subset} of these functions, expressible as a union of two closed Hamming balls with distance-one or distance-two centers. The two collections are finite sets of such subsets, nonempty and disjoint, and the characteristic-function sums are equal at every vertex; no within-collection disjointness is assumed. The formal theorem \texttt{Capsule.original\_question} states for all $n>0$ the existence equivalence $n\geq3$, the least volume two for $n\geq3$, and empty attainable volume sets at $n=1,2$. The cardinality lemma and the pointwise square construction are separate reusable formal declarations. Earlier literature on the internally disjoint variant is credited rather than assumed in the formal endpoint.

\paragraph{AI disclosure.} AI-assisted mathematical exploration, proof development, Lean implementation, manuscript drafting and checking were used. The result is a short direct argument, and the source archive provides the formal definitions and proofs to permit scrutiny. No priority claim is made for the capsule definition or the earlier theorem on disjoint capsule trades.

\end{document}